\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Trails with a loop in transitive graphs: an answer to a question of Grimmett},pdfauthor={Yan Ru Pei},pdfkeywords={self-avoiding walk, trail, connective constant, vertex-transitive graph, height function, bridge, renewal, edge connectivity}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\cG}{\mathcal G}
\newcommand{\cW}{\mathcal W}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cA}{\mathcal A}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\capa}{\operatorname{cap}}
\newcommand{\bd}{\partial}
\newcommand{\up}{\top}
\newcommand{\dn}{\bot}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\Bb}{\bar B}
\newcommand{\xup}[1]{#1^{\uparrow}}
\newcommand{\xdn}[1]{#1^{\downarrow}}

\title{Trails with a loop in transitive graphs:\\ an answer to a question of Grimmett\thanks{Version~2.
Version~1 (\href{https://doi.org/10.5281/zenodo.24100902}{doi:10.5281/zenodo.24100902}; also posted on
alphaXiv) deduced the strict inequality $\mu<\mu_T$ (Corollary~1.5 there) from
\cite[Theorem~6.1]{Grimmett}; this version adds a self-contained proof of it (Theorems~\ref{thm:strict}
and~\ref{thm:insertion}). Theorems~1.3 and~1.4 of version~1 are Theorems~\ref{thm:line}
and~\ref{thm:answer} here, and its Lemmas~2.1--2.3 and Sections~3--6 are
Lemmas~\ref{lem:atoms}--\ref{lem:ears} and Sections~\ref{sec:flow}--\ref{sec:reduction}.}}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24100901}{doi:10.5281/zenodo.24100901}
(all versions)}

\begin{document}
\maketitle

\begin{abstract}
On an infinite, connected, locally finite, vertex-transitive graph $G$ without loops or parallel edges,
the number of $n$-step self-avoiding walks grows like $\mu^n$ and the number of $n$-step trails (walks
that repeat no edge) like $\mu_T^n$, with $\mu\le\mu_T$. Grimmett asked whether $\mu<\mu_T$ whenever $G$
has degree at least $4$ and is not a tree, proved it when $G$ possesses a transitive graph height
function, and asked whether his condition for $\mu<\mu_T$, that a circuit around some cycle occur inside
a bridge that is a trail, holds for every graph height function. Let $G$ have degree at least $4$, not
be a tree, and possess a graph height function $(h,H)$, where $H$ need only act quasi-transitively. We
prove that the condition holds, which answers Grimmett's question, and that $\mu(G)<\mu_T(G)$, which
extends his theorem to every graph height function.

The first result rests on a statement about the graph alone: for every integer-valued function $h$ on
the vertices such that each vertex has a neighbour of smaller and one of larger value, $G$ contains a
doubly infinite trail that is not self-avoiding, along which $h$ tends to $-\infty$ at one end and to
$+\infty$ at the other. Its proof combines a maximal-flow argument in a slab with the fact that every
finite set of vertices of a vertex-transitive graph of degree $d$ has at least $d$ boundary edges, and
treats separately the graphs in which every edge lies in at most one cycle. The second result follows
from the first and an insertion criterion: if some trail satisfying the bridge inequalities for $h$ or
for $-h$ is not self-avoiding, then $\mu<\mu_T$. Its proof inserts such a trail into Kesten's
decomposition of bridges into prime bridges, which serves trails and self-avoiding walks alike, and uses
a form of the Hammersley--Welsh bound to show that the bridge generating function for $h$ or for $-h$
diverges at $1/\mu$.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Walks and trails}

Let $\cG$ be the set of infinite, connected, locally finite, vertex-transitive graphs without loops
or parallel edges, and $\cG_d$ the set of those of degree $d$. Fix $G=(V,E)\in\cG$ and a vertex
$0\in V$, the root. A walk $w=(w_0,w_1,\dots,w_n)$ on $G$ is \emph{self-avoiding} if its vertices are
distinct, and is a \emph{trail} if its edges are distinct, an edge being counted once whatever the
direction in which it is traversed. Let $\sigma_n$ and $\tau_n$ be the numbers of $n$-step
self-avoiding walks and of $n$-step trails starting at $0$. Both sequences are submultiplicative,
so the limits
\[
\mu=\mu(G):=\lim_{n\to\infty}\sigma_n^{1/n},\qquad \mu_T=\mu_T(G):=\lim_{n\to\infty}\tau_n^{1/n}
\]
exist; see \cite{Hammersley} for $\mu$, the \emph{connective constant} of $G$, and
\cite[Section~1]{Grimmett} and the references there for $\mu_T$, its \emph{trail constant}. Every
self-avoiding walk is a trail, so $\mu\le\mu_T$. Equality holds when $G$ has degree $3$, as
Guttmann pointed out \cite{GuttmannI,GuttmannII}, since a walk on such a graph can revisit a
vertex only at its endpoints without repeating an edge; and it holds when $G$ is a tree. Grimmett
asks whether these are the only cases.

\begin{quote}
\textbf{Question} \cite[Question~1.1]{Grimmett}. Let $G\in\cG$. Is it the case that $\mu<\mu_T$ if
and only if $G$ has degree $4$ or more and possesses a cycle?
\end{quote}

A connected graph possesses a cycle exactly when it is not a tree, and we use the two expressions
interchangeably. In \cite{Grimmett} the inequality $\mu<\mu_T$ is proved for graphs in $\cG$ of
degree at least $4$ with a cycle that possess a \emph{transitive} graph height function
\cite[Theorem~1.2]{Grimmett}. The proof has two parts. The first is a criterion, valid for every
graph height function on a graph of degree at least $4$: $\mu<\mu_T$ if and only if an image, under
the group of the height function, of a closed trail around some cycle occurs inside a t-bridge
\cite[Theorem~6.1]{Grimmett}; the precise condition is \eqref{eq:crit} below. The second shows that
the condition holds when the height function is transitive and $G$ is not a tree
\cite[Proposition~6.2]{Grimmett}. Whether the condition holds for every graph height function when
$G$ is not a tree is left open there \cite[Question~6.3]{Grimmett}.

We show that it does (Theorem~\ref{thm:answer}), and we prove $\mu<\mu_T$ for every graph in $\cG$
of degree at least $4$ that is not a tree and possesses a graph height function
(Theorem~\ref{thm:strict}), without using the criterion of \cite{Grimmett}.

\subsection{Height functions, bridges and patterns}

We recall the definitions of \cite{Grimmett}. Graph height functions were introduced by Grimmett
and Li~\cite{GLlocality}.

\begin{definition}[Grimmett {\cite[Definition~4.1]{Grimmett}}]\label{def:height}
A \emph{graph height function} on $G\in\cG$ is a pair $(h,H)$ such that
\begin{enumerate}
\item[(a)] $h:V\to\Z$ and $h(0)=0$;
\item[(b)] $H\le\Aut(G)$ acts quasi-transitively on $G$, and $h$ is $H$-difference-invariant:
$h(\alpha v)-h(\alpha u)=h(v)-h(u)$ for $\alpha\in H$ and $u,v\in V$;
\item[(c)] every vertex $v$ has neighbours $u$ and $w$ with $h(u)<h(v)<h(w)$.
\end{enumerate}
It is \emph{transitive} if $H$ acts transitively.
\end{definition}

Let $(h,H)$ be a graph height function. Following \cite[(4.2), (4.3)]{Grimmett}, consider for a walk
$w=(w_0,\dots,w_n)$ with $n\ge1$ the conditions
\begin{align}
h(w_0)&<h(w_i)\le h(w_n)\qquad\text{for }0<i\le n,\label{eq:bridge}\\
h(w_0)&>h(w_i)\ge h(w_n)\qquad\text{for }0<i\le n.\label{eq:bridgeminus}
\end{align}
A self-avoiding walk satisfying \eqref{eq:bridge} is a \emph{$(+)$bridge}, and one satisfying
\eqref{eq:bridgeminus} is a \emph{$(-)$bridge}; a trail satisfying \eqref{eq:bridge} is a
\emph{$(+)$t-bridge}, and one satisfying \eqref{eq:bridgeminus} is a \emph{$(-)$t-bridge}. In
\cite{Grimmett} these inequalities are introduced for walks that start at the root; here bridges and
t-bridges may start at any vertex $x$, and we then speak of a bridge or t-bridge \emph{from} $x$. The
t-bridge of Theorem~\ref{thm:answer} starts at the root, so that theorem does not depend on whether
the definition of $\Sigma_{T,b}$ below requires this, and Corollary~\ref{cor:if} holds with either
reading. The \emph{span} of a $(\pm)$bridge is
$|h(w_n)-h(w_0)|\ge1$. An edge $\langle w_k,w_{k+1}\rangle$ of a walk $w$ is a \emph{$(+)$cut-edge}
of $w$ if $h(w_i)\le h(w_k)$ for $i\le k$ and $h(w_i)>h(w_k)$ for $i>k$, and a $(-)$cut-edge if the
same holds for $-h$. A \emph{t-pattern} is a trail of length at least $1$ with neither a
$(+)$cut-edge nor a $(-)$cut-edge. A t-pattern $p$ is \emph{$(\pm)$t-bridgeable} if some $(\pm)$t-bridge
contains $\alpha(p)$ for some $\alpha\in H$; the set of $(\pm)$t-bridgeable t-patterns is denoted
$\Sigma^\pm_{T,b}$, and $\Sigma_{T,b}:=\Sigma^+_{T,b}\cup\Sigma^-_{T,b}$ \cite[Section~4.3]{Grimmett}.
For a cycle $C$ of $G$ and a vertex $v$ of $C$, the \emph{circuit} $p(C,v)$ is the closed trail that
starts at $v$, traverses $C$ once and ends at $v$ \cite[Section~6]{Grimmett}. The condition in the
criterion of \cite{Grimmett} is
\begin{equation}\label{eq:crit}
\text{there exist a cycle $C$ and a vertex $v$ of $C$ such that $p(C,v)\in\Sigma_{T,b}$.}
\end{equation}
No self-avoiding walk contains a circuit, so \eqref{eq:crit} provides a pattern that occurs in
t-bridges and in no self-avoiding walk.

\subsection{Main results}

\begin{mainthm}[Answer to {\cite[Question~6.3]{Grimmett}}]\label{thm:answer}
Let $d\ge4$, let $G\in\cG_d$ be not a tree, and let $(h,H)$ be any graph height function on $G$.
Then there exist a cycle $C$ and a vertex $v$ of $C$ such that $p(C,v)\in\Sigma^+_{T,b}$; that is,
\eqref{eq:crit} holds. Moreover, there are $\gamma\in H$ and a $(+)$t-bridge from the root that
contains $\gamma(p(C,v))$ as a consecutive segment.
\end{mainthm}

\begin{mainthm}[Strict inequality]\label{thm:strict}
Let $d\ge4$ and let $G\in\cG_d$ be not a tree. If $G$ possesses a graph height function, then
$\mu(G)<\mu_T(G)$.
\end{mainthm}

In both theorems the group $H$ of the height function need only act quasi-transitively, as in
Definition~\ref{def:height}. Theorem~\ref{thm:strict} contains \cite[Theorem~1.2]{Grimmett}, and is
that theorem without the assumption that the height function be transitive; for $\Z^d$, see also the
outline of Guttmann~\cite{GuttmannII}, recorded in \cite[p.~3]{Grimmett}. It answers
\cite[Question~1.1]{Grimmett} affirmatively for every graph in $\cG$ that possesses a graph height
function. Version~1 of this paper deduced the statement of Theorem~\ref{thm:strict} (Corollary~1.5
there) from Theorem~\ref{thm:answer} and \cite[Theorem~6.1]{Grimmett}; the proof given here is
self-contained and uses only the definitions of \cite{Grimmett}. Instead of a pattern theorem for
trails \cite[Theorem~4.7]{Grimmett}, our proof of Theorem~\ref{thm:strict}, and so of
\cite[Theorem~1.2]{Grimmett}, inserts a single prime bridge that is a trail but not a self-avoiding
walk into Kesten's renewal decomposition of bridges at the point $1/\mu$
(Section~\ref{sec:structure}).

\subsection{Structure of the proofs}\label{sec:structure}

Theorem~\ref{thm:strict} follows from Theorem~\ref{thm:answer} and the following criterion, which
holds for every graph in $\cG$ with a graph height function, whatever its degree.

\begin{theorem}[Insertion criterion]\label{thm:insertion}
Let $G\in\cG$ possess a graph height function $(h,H)$. If, for some vertex $x$, some $(+)$t-bridge or
$(-)$t-bridge from $x$ is not self-avoiding, then $\mu(G)<\mu_T(G)$.
\end{theorem}

\begin{corollary}\label{cor:if}
Let $G\in\cG$ possess a graph height function $(h,H)$. If \eqref{eq:crit} holds, then
$\mu(G)<\mu_T(G)$.
\end{corollary}

\begin{proof}
Some $(\pm)$t-bridge contains $\alpha(p(C,v))$ for some $\alpha\in H$, so its edges include those of
the cycle $\alpha(C)$. The edges of a self-avoiding walk form a path, which contains no cycle. So this
t-bridge is not self-avoiding, and Theorem~\ref{thm:insertion} applies.
\end{proof}

Corollary~\ref{cor:if} is the ``if'' direction of \cite[Theorem~6.1]{Grimmett}.

\begin{proof}[Proof of Theorem~\ref{thm:strict}]
By Theorem~\ref{thm:answer}, \eqref{eq:crit} holds, and Corollary~\ref{cor:if} applies.
\end{proof}

The proof of Theorem~\ref{thm:insertion} rests on a property of self-avoiding bridges that holds for
every graph height function. For $v\in V$ and $z>0$ let $\chi_v(z):=\sum_\omega z^{|\omega|}$, the sum
over all self-avoiding walks $\omega$ from $v$, of length $|\omega|$, the $0$-step walk included, and
let
$B^\pm_x(z):=\sum_w z^{|w|}$, the sum over all $(\pm)$bridges $w$ from $x$; these lie in $[0,\infty]$.
Let $o_1,\dots,o_M$ represent the $H$-orbits of $V$, and let
$\Delta:=\max\{|h(u)-h(w)|:uw\in E\}$, which is finite (Section~\ref{sec:height}).

\begin{theorem}[Bridges on one side]\label{thm:oneside}
Let $G\in\cG$ possess a graph height function $(h,H)$. For every $v\in V$ and every $z>0$,
\begin{equation}\label{eq:HWbound}
\chi_v(z)\ \le\ \frac1z\,\exp\Bigl(\Bigl(1+\frac\Delta z\Bigr)\sum_{i=1}^M
\bigl(B^+_{o_i}(z)+B^-_{o_i}(z)\bigr)\Bigr).
\end{equation}
Consequently there are $i\in\{1,\dots,M\}$ and a sign $s\in\{+,-\}$ with $B^s_{o_i}(1/\mu)=\infty$.
\end{theorem}

For $\Z^d$ with its usual height function, \cite[Corollary~2.8]{BDGS} gives the sharper bound
$\chi_0(z)\le z^{-1}e^{2(B(z)-1)}$, where $B(z)$ is the generating function of bridges from the
origin, the $0$-step walk included, and in particular $B(1/\mu)=\infty$. It is derived there from the
decomposition of Hammersley and Welsh~\cite{HammersleyWelsh}. In general, Theorem~\ref{thm:oneside} is
a generating-function companion of the bridge theorem of Lindorfer~\cite[Theorem~3.2]{Lindorfer},
which states that $\mu$ is the larger of the growth rates of $(+)$bridges and of $(-)$bridges, for
every graph height function on a quasi-transitive graph. Like Lindorfer's theorem,
Theorem~\ref{thm:oneside} holds for every graph height function, unimodular or not.

Theorem~\ref{thm:answer} rests on a statement about a graph and a function on its vertices; no group of
automorphisms is involved beyond the vertex-transitivity of the graph.

\begin{definition}\label{def:line}
Let $h:V\to\Z$. A \emph{line} is a doubly infinite trail $t=(\dots,t_{-1},t_0,t_1,\dots)$ in $G$ such
that $h(t_n)\to-\infty$ as $n\to-\infty$ and $h(t_n)\to+\infty$ as $n\to+\infty$. A line is
\emph{self-avoiding} if its vertices are distinct, and \emph{looped} otherwise.
\end{definition}

\begin{theorem}[Looped lines]\label{thm:line}
Let $d\ge4$, let $G\in\cG_d$ be not a tree, and let $h:V\to\Z$ be any function satisfying condition
\textup{(c)} of Definition~\ref{def:height}: every vertex has a neighbour of strictly smaller value
and a neighbour of strictly larger value. Then $G$ has a looped line.
\end{theorem}

Theorem~\ref{thm:answer} follows from Theorem~\ref{thm:line} by the device of the proof of
\cite[Proposition~6.2]{Grimmett} (Lemma~\ref{lem:reduction}).

\subsection{Remarks}

\begin{remark}[Which graphs have height functions]
Every locally finite Cayley graph of an infinite, finitely generated, elementary amenable group
admits a graph height function $(h,H)$ \cite[Theorem~4.1]{GLamenability}; in the construction
\cite[Theorem~9.1]{GLamenability}, $H$ is a proper normal subgroup of finite index acting by left
multiplication, so that pair is not transitive. The Cayley graph of the Grigorchuk group with
generators $\{a,b,c\}$ \cite[Theorem~5.1]{GLamenability} and the Cayley graph of the Higman group
with its standard generators \cite[Theorem~8.1]{GLamenability} admit no graph height function. The
first has degree $3$, so $\mu=\mu_T$ there; for the second, \cite[Question~1.1]{Grimmett} remains
open.
\end{remark}

\begin{remark}[The hypotheses]\label{rem:hyp}
Theorems~\ref{thm:insertion} and~\ref{thm:oneside} and Corollary~\ref{cor:if} hold for every graph in
$\cG$ with a graph height function. The hypotheses $d\ge4$ and ``not a tree'' of
Theorem~\ref{thm:strict} enter only through Theorem~\ref{thm:answer}, which produces a t-bridge that is
not self-avoiding. On a tree every trail is self-avoiding, and on a graph of degree $3$ every t-bridge
is self-avoiding (Remark~\ref{rem:deg3}); so the hypothesis of Theorem~\ref{thm:insertion} fails in
both cases, as it must.

A looped line passes twice through some vertex and uses four edges there, so the conclusion of
Theorem~\ref{thm:line} never holds for $d\le3$; and it never holds for trees, which have no closed
trail. It can fail when parallel edges are allowed (Example~\ref{ex:doubled}) and when the graph
is not vertex-transitive, even for regular graphs of degree $4$ with a cycle
(Example~\ref{ex:nontransitive}). Integrality of $h$ is used in Theorem~\ref{thm:line} only through
the bound $h(x_i)\ge h(x)+i$ along increasing rays and its analogue for decreasing rays.

We give no explicit lower bound for $\mu_T-\mu$, and we do not consider graphs that are only
quasi-transitive.
\end{remark}

\subsection{Ideas of the proofs}

\emph{The strict inequality.} Fix a vertex $o$ in an $H$-orbit at which Theorem~\ref{thm:oneside}
gives divergence, say for $h$. The $(+)$bridges from $o$ that end in the orbit $Ho$ factor uniquely
into prime bridges, each moved by an element of $H$: a bridge is cut at its $(+)$cut-edges that start
in $Ho$, as in Kesten's renewal decomposition~\cite{Kesten}. They thus correspond bijectively, with
lengths adding, to the finite nonempty sequences of prime elements. Self-avoidance plays no role in
the cutting, so the $(+)$t-bridges from $o$ that end in $Ho$ factor in the same way and correspond in
the same way to the finite nonempty sequences of prime t-bridges, and a t-bridge is self-avoiding
exactly when its prime factors are (Lemma~\ref{lem:renewal}). Divergence of the bridge generating
function at $z_c:=1/\mu$ forces the generating function $Q$ of self-avoiding primes to satisfy
$Q(z_c)\ge1$. A t-bridge that is not self-avoiding has a prime factor $\xi_*$ that is not
self-avoiding. Adding $z^{|\xi_*|}$ to a large finite part of $Q$ gives a polynomial that exceeds $1$
at $z_c$, hence at some $z_1<z_c$, and the finite sequences of the corresponding primes give distinct
trails, so that $\mu_T\ge1/z_1>\mu$.

Theorem~\ref{thm:oneside} supplies divergence on one side only, and it can fail on the other
(Remark~\ref{rem:oneside}); so the non-self-avoiding prime must be produced on the side where
divergence holds. The hypothesis of Theorem~\ref{thm:insertion} is symmetric in $h$ and $-h$, and a
$(-)$t-bridge that is not self-avoiding, reversed and extended by one step, is a $(+)$t-bridge that is
not self-avoiding (Lemma~\ref{lem:nonsawprime}). Theorem~\ref{thm:oneside} is proved with the unfolding
of Hammersley and Welsh~\cite{HammersleyWelsh}, which cuts a self-avoiding walk at its last minimum
and splits the two parts into bridges of decreasing spans. We decompose the part before the last
minimum forwards from the start vertex $v$; each of its pieces, reversed and extended by one step at
its first vertex, becomes a bridge anchored at a vertex that the preceding pieces determine. Every
count is thus a count of walks starting at a given vertex.

\emph{Looped lines.} That a looped line yields \eqref{eq:crit} is the device used in the proof of
\cite[Proposition~6.2]{Grimmett}: a suitable finite piece of the line, joined to the root by a
connector, is a t-bridge that contains a circuit. We write this out in Lemma~\ref{lem:reduction}.
The work is in finding a looped line.

By condition (c), every vertex is the starting point of a strictly increasing ray and of a
strictly decreasing ray. Given a cycle $Z$ through a vertex $v$, one would like to arrive at $v$
along a ray coming from height $-\infty$, go around $Z$, and leave along a ray to height
$+\infty$, with the two rays and $Z$ edge-disjoint. In \cite{Grimmett} this is carried out when the
height function is transitive, where the local picture is the same at every vertex. For a general
function $h$ we do not see how to fix the cycle in advance, since the edges at $v$ outside $Z$ may
lead only into parts of the graph from which every descent meets $Z$. We choose the cycle and the
two rays together, by a flow.

Suppose that two vertices $u\ne v$ are joined by three edge-disjoint paths. In a large finite piece
of the slab $\{|h|<N\}$ containing these paths, we ask for four units of flow out of $v$: two to
$u$, one to the region $\{h\ge N\}$ and one to the region $\{h\le-N\}$. Such a flow decomposes into
two edge-disjoint paths from $v$ to $u$, which form a closed trail through $v$, a path from $v$ to
height $N$ and a path from $v$ to height $-N$, all edge-disjoint; monotone rays beyond the slab
complete a looped line. By the max-flow min-cut theorem \cite{FordFulkerson}, the flow exists
unless some cut has capacity three. The three paths force such a cut to consist of one edge of
each of them. The monotone rays, which leave the slab within $2N$ steps, then force the part of
the graph cut off around $v$ to stay within a bounded distance of the three paths, so that it is a
finite set of vertices whose only boundary edges in $G$ are the three cut edges. In a
vertex-transitive graph of degree $d\ge4$ this is impossible: a finite set of vertices has at least
$d$ boundary edges, by the atom argument of Watkins~\cite{Watkins} and Mader~\cite{Mader}
(Lemma~\ref{lem:atoms}).

If no two vertices are joined by three edge-disjoint paths, then every edge lies in at most one
cycle, and the graph is a tree-like arrangement of cycles and of edges whose removal disconnects
it. By vertex-transitivity every vertex lies on the same number $\kappa\ge1$ of cycles. If
$\kappa\ge2$, a strictly increasing doubly infinite path around which no loop can be inserted must
use an edge of every cycle through each of its vertices; rerouting it around one cycle then
produces a vertex at which a second cycle is free, and a loop is inserted there. If $\kappa=1$,
every vertex has at least two disconnecting edges, and a loop around the cycle through a vertex can
be inserted between one such edge leading to height $-\infty$ and another leading to height
$+\infty$. We show that some vertex has such a pair: otherwise the property of leading only
upwards would propagate from a vertex to its neighbours and contradict the existence of a
decreasing ray (Section~\ref{sec:cactus}).

\emph{Organisation.} Section~\ref{sec:prelim} fixes conventions. Sections~\ref{sec:insertion}
to~\ref{sec:renewal} prove Theorems~\ref{thm:insertion} and~\ref{thm:oneside}: the insertion argument in
Section~\ref{sec:insertion}, the one-sided divergence in Section~\ref{sec:oneside}, and in
Section~\ref{sec:renewal} the renewal decomposition (Lemma~\ref{lem:renewal}) and a prime t-bridge
with a loop (Lemma~\ref{lem:nonsawprime}). Sections~\ref{sec:graphs} to~\ref{sec:proofs} prove
Theorem~\ref{thm:line}, and Section~\ref{sec:reduction} deduces Theorem~\ref{thm:answer}.
Appendix~\ref{app:HW} contains the Hammersley--Welsh decomposition and Appendix~\ref{app:connectors}
the construction of connectors.

\section{Preliminaries}\label{sec:prelim}

Throughout, $G=(V,E)\in\cG$ has degree $d$. A \emph{walk} is a finite or infinite sequence of vertices
in which consecutive vertices are adjacent; since $G$ has no parallel edges, a walk determines the
edges it traverses. The edge with endpoints $x$ and $y$ is written $xy$ or $\langle x,y\rangle$. A
finite walk $w=(w_0,\dots,w_n)$ has length $|w|:=n$ and is a walk \emph{from}
$w_0$. For finite walks $w$ and $w'$ with $w'_0=w_n$, the \emph{concatenation} is
$w\cdot w':=(w_0,\dots,w_n,w'_1,\dots,w'_{n'})$. The \emph{reversal} of $w$ is
$w^\rev:=(w_n,\dots,w_0)$, and $\alpha(w):=(\alpha(w_0),\dots,\alpha(w_n))$ for $\alpha\in\Aut(G)$.
Erasing loops from a finite walk from $x$ to $y$ gives a self-avoiding walk from $x$ to $y$ whose
vertices are among those of the walk.

A \emph{path} is a self-avoiding walk; it may be finite, infinite in one direction (a \emph{ray}) or
doubly infinite. Paths are \emph{edge-disjoint} if no edge lies on two of them. A \emph{cycle} is a
finite connected subgraph in which every vertex has degree $2$; it has at least three edges, because
$G$ has no loops or parallel edges, and the closed walks called cycles in \cite{Grimmett} are its
traversals. An \emph{isthmus} is an edge whose deletion disconnects $G$; we avoid the usual word
``bridge'' for it. For $K\subset V$, $\bd K$ is the set of edges with exactly one endpoint in $K$. We
write $\dist$ for the graph distance and $B(v,R):=\{x:\dist(v,x)\le R\}$, a finite set.

Let $h:V\to\Z$ satisfy condition (c). From every vertex $x$ there is an \emph{increasing ray}
$(x=x_0,x_1,\dots)$ with $h(x_{i+1})>h(x_i)$ for all $i$, so that $h(x_i)\ge h(x)+i$, and a
\emph{decreasing ray}. They are paths because the values of $h$ along them are distinct. An
\emph{up-ray} from $x$ is a ray from $x$ along which $h\to+\infty$, and a \emph{down-ray} is one
along which $h\to-\infty$; these need not be monotone. A decreasing ray from $x$, reversed and
followed by an increasing ray from $x$, is a strictly increasing doubly infinite path: a
self-avoiding line through $x$.

\begin{lemma}[Submultiplicativity]\label{lem:fekete}
For every $v\in V$ and $n\ge0$, the numbers of $n$-step self-avoiding walks and of $n$-step trails from
$v$ are $\sigma_n$ and $\tau_n$. Moreover $\sigma_n\ge\mu^n$ for all $n$, so that $\chi_v(1/\mu)=\infty$.
\end{lemma}

\begin{proof}
The first statement holds because $\Aut(G)$ acts transitively. An $(m+n)$-step self-avoiding walk from
$0$ is an $m$-step self-avoiding walk from $0$ followed by an $n$-step self-avoiding walk from its last
vertex, so $\sigma_{m+n}\le\sigma_m\sigma_n$. By Fekete's lemma~\cite{Fekete},
$\mu=\inf_n\sigma_n^{1/n}$, so $\sigma_n\ge\mu^n$ and
$\chi_v(1/\mu)=\sum_n\sigma_n\mu^{-n}=\infty$.
\end{proof}

\subsection{Graph height functions}\label{sec:height}

In this subsection, in Sections~\ref{sec:insertion} to~\ref{sec:renewal} and in the appendices,
$(h,H)$ is a graph height function on $G$. Fix for every $x\in V$ neighbours $\xup x$ and $\xdn x$
with $h(\xdn x)<h(x)<h(\xup x)$; iterating $x\mapsto\xup x$ gives an increasing ray, and iterating
$x\mapsto\xdn x$ a decreasing ray. Let $o_1,\dots,o_M$ represent the $H$-orbits of $V$, and
$\Delta:=\max\{|h(u)-h(w)|:uw\in E\}$. Every edge is the image under an element of $H$ of one of the
finitely many edges at $o_1,\dots,o_M$, and $|h(\alpha u)-h(\alpha w)|=|h(u)-h(w)|$ for $\alpha\in H$;
so $1\le\Delta<\infty$.

The pair $(h,H)$ is a graph height function if and only if $(-h,H)$ is one
\cite[Section~4.1]{Grimmett}. The $(\pm)$bridges, $(\pm)$t-bridges and $(\pm)$cut-edges for $-h$ are
the $(\mp)$ ones for $h$, and $\mu$ and $\mu_T$ do not involve $h$.

\begin{lemma}[Invariance]\label{lem:invariance}
Let $\alpha\in H$ and $x\in V$. The map $w\mapsto\alpha(w)$ is a length-preserving bijection from the
walks from $x$ onto the walks from $\alpha x$; it maps self-avoiding walks to self-avoiding walks and
trails to trails, and $h(\alpha(w_i))-h(\alpha(w_j))=h(w_i)-h(w_j)$ for all $i,j$. In particular it
maps the $(\pm)$bridges and $(\pm)$t-bridges from $x$ of span $a$ onto those from $\alpha x$ of span
$a$, and the $(\pm)$cut-edges of $w$ onto those of $\alpha(w)$.
\end{lemma}

\begin{proof}
An automorphism preserves adjacency and is injective on vertices and on edges, and $\alpha^{-1}\in H$
gives the inverse map. The height identity is difference-invariance, and the definitions of bridges,
spans and cut-edges involve only differences of heights.
\end{proof}

\section{The insertion criterion}\label{sec:insertion}

In this section we prove Theorem~\ref{thm:insertion}, using Theorem~\ref{thm:oneside} (proved in
Section~\ref{sec:oneside}), a renewal decomposition of bridges (Lemma~\ref{lem:renewal}, proved in
Section~\ref{sec:renewal}) and connectors (Lemma~\ref{lem:connectors}, proved in
Appendix~\ref{app:connectors}).

\subsection{Prime bridges}

Fix $o\in V$. For every $v\in Ho$ fix $\gamma_v\in H$ with $\gamma_v(o)=v$, with $\gamma_o$ the
identity. Let $\cW_T(o)$ be the set of $(+)$t-bridges from $o$ whose last vertex lies in $Ho$, and let
$\cW(o)$ be the set of its self-avoiding elements. For $w=(w_0,\dots,w_n)\in\cW_T(o)$, an index
$k\in\{1,\dots,n-1\}$ is a \emph{renewal index} of $w$ if $w_k\in Ho$ and $\langle w_k,w_{k+1}\rangle$
is a $(+)$cut-edge of $w$. An element of $\cW_T(o)$ is \emph{prime} if it has no renewal index. Let
$\cP_T(o)$ be the set of prime elements of $\cW_T(o)$ and $\cP(o):=\cP_T(o)\cap\cW(o)$. For
$w,w'\in\cW_T(o)$, with $v$ the last vertex of $w$, put
\[
w\oplus w':=w\cdot\gamma_v(w'),
\]
and write $\xi_1\oplus\xi_2\oplus\dots\oplus\xi_r$ for
$(\cdots((\xi_1\oplus\xi_2)\oplus\xi_3)\cdots)\oplus\xi_r$. This concatenation is that of
\cite[Section~3]{Lindorfer} and \cite[Section~5.1]{Grimmett}; the restriction to bridges from $o$ that
end in $Ho$ corresponds to the $(i,i)$-ebridges of \cite[Section~5.3]{Grimmett}.

The first edge of an element of $\cW_T(o)$ is always a $(+)$cut-edge, and $k\ge1$ excludes it. Apart
from the restriction to the orbit $Ho$, primality is the notion of
\cite[Definitions~3.1 and~4.2]{Grimmett}, which \cite[Section~4.3]{Grimmett} also applies to t-bridges,
and the decomposition below is Kesten's renewal decomposition of bridges into prime
bridges~\cite{Kesten}, see \cite[(3.14)]{Grimmett}. No self-avoidance enters the definitions, so trails
and self-avoiding walks are decomposed together.

\begin{lemma}[Renewal decomposition]\label{lem:renewal}
Let $o\in V$.
\begin{enumerate}
\item[\textup{(a)}] If $w,w'\in\cW_T(o)$, then $w\oplus w'\in\cW_T(o)$ and $|w\oplus w'|=|w|+|w'|$;
and $w\oplus w'$ is self-avoiding if and only if $w$ and $w'$ are.
\item[\textup{(b)}] Every $w\in\cW_T(o)$ can be written as $w=\xi_1\oplus\dots\oplus\xi_r$ with
$r\ge1$ and $\xi_1,\dots,\xi_r\in\cP_T(o)$, and $r$ and $\xi_1,\dots,\xi_r$ are determined
by $w$. Moreover, $w\in\cW(o)$ if and only if $\xi_1,\dots,\xi_r\in\cP(o)$.
\item[\textup{(c)}] For every $\cA\subset\cP_T(o)$, the map
$(\xi_1,\dots,\xi_r)\mapsto\xi_1\oplus\dots\oplus\xi_r$ is injective on the finite nonempty
sequences of elements of $\cA$. For $z\ge0$, in $[0,\infty]$,
\[
\sum_{w\in\cW(o)}z^{|w|}=\sum_{r\ge1}Q(z)^r,\qquad Q(z):=\sum_{\xi\in\cP(o)}z^{|\xi|},
\]
and likewise for $\cW_T(o)$ and $\cP_T(o)$.
\end{enumerate}
\end{lemma}

\begin{lemma}[A prime t-bridge with a loop]\label{lem:nonsawprime}
Suppose that, for some vertex $x$, some $(+)$t-bridge or $(-)$t-bridge from $x$ is not self-avoiding.
Then for every $o\in V$ the set $\cP_T(o)$ contains an element that is not self-avoiding.
\end{lemma}

For $v\in V$, Lemma~\ref{lem:connectors} with $x=v$ and $y=o$ gives a path $\eta_v$ from $v$ of length
between $1$ and $L$, where $L<\infty$ does not depend on $v$, whose last vertex lies in $Ho$, such
that every vertex of $\eta_v$ other than $v$ is higher than $v$ and every vertex other than the last is
lower than the last.

\subsection{Proof of Theorem~\ref*{thm:insertion}}

Let $z_c:=1/\mu$. By Theorem~\ref{thm:oneside} there are $i$ and a sign $s$ with
$B^s_{o_i}(z_c)=\infty$. If $s=-$, replace $h$ by $-h$ (Section~\ref{sec:height}); the hypothesis of
Theorem~\ref{thm:insertion} is symmetric in the two signs. So we may assume that
$B^+_o(z_c)=\infty$, where $o:=o_i$, and we use the notation of the previous subsection for this $o$.

\emph{Step 1: the generating function of $\cW(o)$ diverges at $z_c$.} For a $(+)$bridge $w$ from $o$
with last vertex $v$, let $\Phi(w):=w\cdot\eta_v$. The vertices of $\eta_v$ other than $v$ are higher
than $v$, which is a highest vertex of $w$ by \eqref{eq:bridge}. So $\Phi(w)$ is self-avoiding, it
satisfies \eqref{eq:bridge}, and it ends in $Ho$: $\Phi(w)\in\cW(o)$. If $\Phi(w)=\Phi(\tilde w)$ with
$w\ne\tilde w$, then $w$ and $\tilde w$ are initial segments of the same walk, so $|w|\ne|\tilde w|$;
and $|\Phi(w)|-L\le|w|\le|\Phi(w)|-1$. Hence every element of $\cW(o)$ has at most $L$ preimages.
An increasing ray from $0$ shows that $\sigma_n\ge1$ for all $n$, so $\mu\ge1$ and $z_c\le1$. Hence
$z_c^m\le z_c^{-L}$ for $-L\le m\le-1$, and
\[
\infty=B^+_o(z_c)=\sum_w z_c^{|w|}\ \le\ L\,z_c^{-L}\sum_{w'\in\cW(o)}z_c^{|w'|}.
\]

\emph{Step 2: $Q(z_c)\ge1$.} By Lemma~\ref{lem:renewal}(c),
$\sum_{w\in\cW(o)}z_c^{|w|}=\sum_{r\ge1}Q(z_c)^r$. If $Q(z_c)<1$, the right side would be finite.

\emph{Step 3: insertion of a loop.} By Lemma~\ref{lem:nonsawprime}, applied to the hypothesis of
Theorem~\ref{thm:insertion}, there is $\xi_*\in\cP_T(o)$ that is not self-avoiding, so that
$\xi_*\notin\cP(o)$. Since $Q(z_c)\ge1>1-z_c^{|\xi_*|}$ and $Q(z_c)$ is a sum of positive terms, there
is a finite set $\cF\subset\cP(o)$ with $\sum_{\xi\in\cF}z_c^{|\xi|}>1-z_c^{|\xi_*|}$. Let
$\cA:=\cF\cup\{\xi_*\}$ and $P(z):=\sum_{\xi\in\cA}z^{|\xi|}$. This polynomial satisfies
$P(z_c)>1$, so by continuity $P(z_1)>1$ for some $z_1\in(0,z_c)$.

\emph{Step 4: many trails.} By Lemma~\ref{lem:renewal}(a) and~(c), the walks
$\xi_1\oplus\dots\oplus\xi_r$ with $r\ge1$ and $\xi_1,\dots,\xi_r\in\cA$ are pairwise
distinct trails from $o$, of lengths $|\xi_1|+\dots+|\xi_r|$. By Lemma~\ref{lem:fekete}, $\tau_n$
is also the number of $n$-step trails from $o$. Hence
\[
\sum_{n\ge1}\tau_nz_1^n\ \ge\ \sum_{r\ge1}P(z_1)^r=\infty,
\]
so $\limsup_n\tau_n^{1/n}\ge1/z_1$, and $\mu_T\ge1/z_1>1/z_c=\mu$. \qed

\begin{remark}[On the proof]\label{rem:insertion}
Step~2 is the easy half of Kesten's relation~\cite{Kesten}, see \cite[(3.16)]{Grimmett}; only the
inequality $Q(z_c)\ge1$ and the continuity of a polynomial are used. The proof needs the bridge
generating function to diverge at $z_c$ on the side where $\xi_*$ is inserted. On the other side it may
be finite at $z_c$ (Remark~\ref{rem:oneside}), and then, by Lemma~\ref{lem:renewal}(c), the
corresponding generating function of self-avoiding primes is less than $1$ at $z_c$.
\end{remark}

\begin{remark}[Degree three]\label{rem:deg3}
If $d=3$, every $(+)$t-bridge $w=(w_0,\dots,w_n)$ is self-avoiding, in accordance with $\mu=\mu_T$. The
vertex $w_0$ is not revisited, since $h(w_i)>h(w_0)$ for $i\ge1$. A revisit $w_i=w_j$ with $0<i<j<n$
uses four distinct edges at that vertex. A revisit $w_i=w_n$ with $0<i<n$ uses three distinct edges
$\langle w_{i-1},w_i\rangle$, $\langle w_i,w_{i+1}\rangle$, $\langle w_{n-1},w_n\rangle$ at $w_n$,
whose other endpoints are three distinct neighbours of height at most $h(w_n)$ by \eqref{eq:bridge};
for $d=3$ these are all the neighbours of $w_n$, contrary to condition (c). The same holds for
$(-)$t-bridges.
\end{remark}

\section{Bridges on one side: proof of Theorem~\ref*{thm:oneside}}\label{sec:oneside}

For $x\in V$, $a\ge1$ and $z>0$, let $B^\pm_x(a;z)$ be the sum of $z^{|w|}$ over the $(\pm)$bridges $w$
from $x$ of span $a$, and put
\[
\Bb^\pm_a(z):=\sup_{x\in V}B^\pm_x(a;z),\qquad \Theta(z):=\sum_{a\ge1}\bigl(\Bb^+_a(z)+\Bb^-_a(z)\bigr).
\]
All these lie in $[0,\infty]$. By Lemma~\ref{lem:invariance}, $B^\pm_x(a;z)$ depends only on the orbit
$Hx$, so $\Bb^\pm_a(z)=\max_iB^\pm_{o_i}(a;z)\le\sum_iB^\pm_{o_i}(a;z)$, and therefore
\begin{equation}\label{eq:Theta}
\Theta(z)\le\sum_{i=1}^M\bigl(B^+_{o_i}(z)+B^-_{o_i}(z)\bigr).
\end{equation}
A \emph{half-space walk} from $y$ is a self-avoiding walk $(y=v_0,\dots,v_n)$ with $n\ge1$ and
$h(v_0)<h(v_i)$ for $1\le i\le n$. The following decomposition is due to Hammersley and
Welsh~\cite{HammersleyWelsh}; see \cite[proof of Proposition~2.5, (2.8)--(2.9)]{BDGS} and, for graph
height functions, \cite[p.~6]{Lindorfer}. We prove it in Appendix~\ref{app:HW}.

\begin{lemma}[Hammersley--Welsh decomposition]\label{lem:HW}
Every half-space walk $\omega$ from $y$ is a concatenation $\omega=\pi_1\cdot\pi_2\cdots\pi_k$, with
$k\ge1$ and $\pi_1,\dots,\pi_k$ determined by $\omega$, in which $\pi_1$ starts at $y$, $\pi_j$ is a
$(+)$bridge for odd $j$ and a $(-)$bridge for even $j$, and the spans $a_j$ of $\pi_j$ satisfy
$a_1>a_2>\dots>a_k\ge1$.
\end{lemma}

The next lemma turns a reversed bridge into a bridge that starts next to its first vertex. This is
what allows us to count every piece forward.

\begin{lemma}[Reversed bridges]\label{lem:RV}
Let $\pi$ be a $(+)$bridge of span $a$ and length $p$ whose last vertex is $x$, and let
$\rho:=\pi^\rev=(x=\rho_0,\dots,\rho_p)$. Then $\hat\rho:=(\xup x,\rho_0,\dots,\rho_p)$ is a
$(-)$bridge from $\xup x$ of length $p+1$ and span $a+h(\xup x)-h(x)\in[a+1,a+\Delta]$. Likewise, if
$\pi$ is a $(-)$bridge, then $\hat\rho:=(\xdn x,\rho_0,\dots,\rho_p)$ is a $(+)$bridge from $\xdn x$ of
length $p+1$ and span $a+h(x)-h(\xdn x)\in[a+1,a+\Delta]$. In both cases $\rho$ is $\hat\rho$ without
its first vertex.
\end{lemma}

\begin{proof}
Let $\pi$ be a $(+)$bridge. Read backwards, \eqref{eq:bridge} for $\pi$ says that
$h(\rho_p)<h(\rho_i)\le h(\rho_0)=h(x)$ for $0\le i<p$. Every vertex of $\rho$ has height at most
$h(x)<h(\xup x)$, so $\xup x$ is not on $\rho$ and $\hat\rho$ is self-avoiding. After its first vertex
all heights on $\hat\rho$ are less than $h(\xup x)$ and at least $h(\rho_p)$, which is
\eqref{eq:bridgeminus}. The span is $h(\xup x)-h(\rho_p)=(h(\xup x)-h(x))+a$, and
$1\le h(\xup x)-h(x)\le\Delta$. The case of a $(-)$bridge is the same with $h$ replaced by $-h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:oneside}]
Fix $z>0$ and $v\in V$. All sums below have nonnegative terms and lie in $[0,\infty]$.

\emph{Step 1: half-space walks.} For $y\in V$ let $\cU_y$ be the set of half-space walks from $y$
together with the $0$-step walk $(y)$, and $U_y(z):=\sum_{\omega\in\cU_y}z^{|\omega|}$. Fix $k\ge1$ and
integers $a_1>\dots>a_k\ge1$. By Lemma~\ref{lem:HW}, a half-space walk from $y$ with these spans is the
concatenation of a $(+)$bridge $\pi_1$ from $y$ of span $a_1$, a $(-)$bridge $\pi_2$ of span $a_2$
from the last vertex of $\pi_1$, and so on, and the walk determines its pieces. Summing first over
$\pi_k$ with $\pi_1,\dots,\pi_{k-1}$ fixed, then over $\pi_{k-1}$, and so on, and bounding each inner
sum by its supremum over the starting vertex, the contribution of these spans to $U_y(z)$ is at most
$\prod_{j=1}^k(\Bb^+_{a_j}(z)+\Bb^-_{a_j}(z))$. A strictly decreasing finite sequence of positive
integers is the same as a finite nonempty subset of $\N=\{1,2,\dots\}$, so
\[
U_y(z)\ \le\ 1+\sum_{\emptyset\ne A\subset\N\text{ finite}}\ \prod_{a\in A}\bigl(\Bb^+_a(z)+\Bb^-_a(z)\bigr)
=\prod_{a\ge1}\bigl(1+\Bb^+_a(z)+\Bb^-_a(z)\bigr)\ \le\ e^{\Theta(z)},
\]
using $1+t\le e^t$. This is the generating-function form of the Hammersley--Welsh bound
\cite[proof of Corollary~2.8, (2.21)--(2.23)]{BDGS}, with both signs of bridges kept in place of a
reflection.

\emph{Step 2: walks ending at a strict minimum.} Let $\cD_v$ be the set of self-avoiding walks
$\omega=(v=\omega_0,\dots,\omega_m)$ with $m\ge1$ and $h(\omega_m)<h(\omega_i)$ for $0\le i<m$, and
$D_v(z):=\sum_{\omega\in\cD_v}z^{|\omega|}$. For $\omega\in\cD_v$, the reversal $\omega^\rev$ is a
half-space walk from $\omega_m$; let $\pi_1,\dots,\pi_k$, with spans $a_1>\dots>a_k$, be its pieces
from Lemma~\ref{lem:HW}. Then
\[
\omega=\rho_1\cdot\rho_2\cdots\rho_k,\qquad \rho_l:=\pi_{k+1-l}^\rev,
\]
where $\rho_1$ starts at $v$ and $\rho_l$ starts at the last vertex of $\rho_{l-1}$. Each $\rho_l$ is the
reversal of a $(+)$bridge or of a $(-)$bridge of span $a_{k+1-l}$, and it \emph{starts} at a vertex
determined by $\rho_1,\dots,\rho_{l-1}$. For $x\in V$ and $a\ge1$ let $\cR_x(a)$ be the set of walks
$\rho$ from $x$ such that $\rho^\rev$ is a $(+)$bridge or a $(-)$bridge of span $a$, and
\[
g(a):=\sup_{x\in V}\sum_{\rho\in\cR_x(a)}z^{|\rho|}.
\]
By Lemma~\ref{lem:RV}, the map $\rho\mapsto\hat\rho$ is injective on the reversals of $(+)$bridges in
$\cR_x(a)$ and on the reversals of $(-)$bridges in $\cR_x(a)$, with $|\hat\rho|=|\rho|+1$, and
$\hat\rho$ is a $(-)$bridge from $\xup x$, respectively a $(+)$bridge from $\xdn x$, of span in
$[a+1,a+\Delta]$. Hence
\[
g(a)\le\frac1z\sum_{\delta=1}^{\Delta}\bigl(\Bb^+_{a+\delta}(z)+\Bb^-_{a+\delta}(z)\bigr),\qquad
\sum_{a\ge1}g(a)\le\frac{\Delta}{z}\,\Theta(z).
\]
As in Step~1, since $\omega$ determines $(\rho_1,\dots,\rho_k)$, the spans of $\rho_1,\dots,\rho_k$ form
a finite nonempty set, and each inner sum is bounded by its supremum over the starting vertex, we
obtain
\[
D_v(z)\ \le\ \prod_{a\ge1}\bigl(1+g(a)\bigr)-1\ \le\ \exp\Bigl(\frac\Delta z\,\Theta(z)\Bigr).
\]

\emph{Step 3: all self-avoiding walks.} As in \cite{HammersleyWelsh}, see
\cite[(2.14)--(2.15)]{BDGS}, we cut at the last minimum. Let $\omega=(v=v_0,\dots,v_n)$ be a
self-avoiding walk with
$n\ge0$, and let $l$ be the largest index at which $\min_jh(v_j)$ is attained. Then
$\omega'':=(v_l,\dots,v_n)\in\cU_{v_l}$, because $h(v_i)>h(v_l)$ for $i>l$. Also
$\omega':=(v_0,\dots,v_l,\xdn{v_l})\in\cD_v$, because $h(\xdn{v_l})<h(v_l)\le h(v_i)$ for all $i$, so
that $\xdn{v_l}$ is not on $\omega$ and is the strict minimum of $\omega'$. The map
$\omega\mapsto(\omega',\omega'')$ is injective, as $\omega$ is $\omega'$ without its last vertex
followed by $\omega''$, and $|\omega|=|\omega'|-1+|\omega''|$. Summing over $\omega''$ first, whose
starting vertex is determined by $\omega'$,
\[
\chi_v(z)\ \le\ \frac1z\,D_v(z)\,\sup_{y\in V}U_y(z)\ \le\ \frac1z\exp\Bigl(\Bigl(1+\frac\Delta z\Bigr)\Theta(z)\Bigr),
\]
and \eqref{eq:Theta} gives \eqref{eq:HWbound}.

\emph{Conclusion.} By Lemma~\ref{lem:fekete}, $\chi_v(1/\mu)=\infty$, so the sum on the right of
\eqref{eq:HWbound} is infinite at $z=1/\mu$. Since $M<\infty$, one of its terms is infinite.
\end{proof}

\begin{remark}[Forward anchoring]\label{rem:forward}
In Step~2 the part of the walk before its last minimum is decomposed forwards from $v$, and each piece
is converted into a bridge anchored at a vertex determined by what precedes it. Every count in the
proof is therefore a count of walks starting at a given vertex, and the argument uses nothing about
$H$ beyond Definition~\ref{def:height}.
\end{remark}

\begin{remark}[One side only]\label{rem:oneside}
Theorem~\ref{thm:oneside} cannot be improved to both sides. Let $G$ be the $4$-regular tree, $h$ a
horofunction in which every vertex has one neighbour one level higher and three neighbours one level
lower, and $H$ the stabiliser of the corresponding end, which acts transitively. The only step up
from a vertex leads to its parent, so a self-avoiding walk that has made a step down never steps up
again. Hence a $(+)$bridge, whose last vertex is a highest one, goes straight up, and a $(-)$bridge,
which begins with a step down, goes straight down: from each vertex there are one $(+)$bridge and
$3^n$ $(-)$bridges of length $n$. Here $\mu=3$, so $B^+_0(1/3)<\infty=B^-_0(1/3)$.
\end{remark}

\section{Proofs of Lemmas~\ref*{lem:renewal} and~\ref*{lem:nonsawprime}}\label{sec:renewal}

\begin{proof}[Proof of Lemma~\ref{lem:renewal}]
(a) Let $w=(w_0,\dots,w_n)$ and $w'=(w'_0,\dots,w'_{n'})$ be in $\cW_T(o)$, let $v:=w_n$ and
$w'':=w\oplus w'$. By difference-invariance, $h(\gamma_v(w'_i))-h(v)=h(w'_i)-h(o)>0$ for $i\ge1$, and
$\gamma_v(w'_{n'})$ has the largest height on $\gamma_v(w')$. By \eqref{eq:bridge} for $w$, every
vertex of $w$ has height at most $h(v)$. So every edge of $w$ has both endpoints of height at most
$h(v)$, while every edge of $\gamma_v(w')$ has an endpoint of height greater than $h(v)$: the two edge
sets are disjoint, and $w''$ is a trail. Every vertex of $\gamma_v(w')$ other than $v$ has height
greater than $h(v)$, so it is not on $w$; thus $w''$ is self-avoiding if and only if $w$ and
$\gamma_v(w')$ are, that is, by Lemma~\ref{lem:invariance}, if and only if $w$ and $w'$ are. The
vertices of $w''$ after $o$ lie on $w$, with height greater than $h(o)$, or have height greater than
$h(v)>h(o)$; and the last vertex is a highest one. So $w''$ satisfies \eqref{eq:bridge}, and it ends in
$\gamma_v(Ho)=Ho$.

\emph{The renewal indices of $w''$} are those of $w$, the index $n$, and $n+k'$ for each renewal index
$k'$ of $w'$. For $k<n$, the conditions $h(w''_i)>h(w''_k)$ with $i>n$ hold automatically since
$h(w''_i)>h(v)\ge h(w''_k)$, and the other conditions involve only $w$; so $k$ is a renewal index of
$w''$ if and only if it is one of $w$. For $k=n$: $w''_n=v\in Ho$, $h(w''_i)\le h(v)$ for $i\le n$ and
$h(w''_i)>h(v)$ for $i>n$, and $1\le n\le n+n'-1$. For $k=n+k'$ with $1\le k'\le n'-1$: the conditions
$h(w''_i)\le h(w''_k)$ with $i\le n$ hold automatically since $h(w''_i)\le h(v)<h(w''_k)$, as does the
condition $h(w'_0)\le h(w'_{k'})$ in $w'$; the remaining conditions are those for $k'$ in $w'$,
transported by $\gamma_v$ (Lemma~\ref{lem:invariance}); and $w''_k\in Ho$ if and only if
$w'_{k'}\in Ho$, because $\gamma_v\in H$.

(b) Existence is proved by induction on the number of renewal indices. If there is none, take $r=1$.
Otherwise let $k$ be the largest renewal index of $w=(w_0,\dots,w_n)$, and put
$w^-:=(w_0,\dots,w_k)$ and $\xi:=\gamma_{w_k}^{-1}((w_k,\dots,w_n))$. Then $w^-\in\cW_T(o)$: its
heights after $w_0$ exceed $h(o)$ by \eqref{eq:bridge} for $w$ and are at most $h(w_k)$ by the
cut-edge condition, and $w_k\in Ho$. Also $\xi\in\cW_T(o)$: it starts at $o$, its heights after the
start exceed $h(o)$ by the cut-edge condition and Lemma~\ref{lem:invariance}, its last vertex is
highest by \eqref{eq:bridge} for $w$, and it ends in $Ho$. Moreover $w=w^-\oplus\xi$. By the
description of renewal indices, those of $w$ are those of $w^-$, the index $k$, and $k$ plus those of
$\xi$. As $k$ is the largest, $\xi$ has none, so $\xi\in\cP_T(o)$, and $w^-$ has fewer renewal
indices than $w$.

For uniqueness, if $w=\xi_1\oplus\dots\oplus\xi_r$ with $\xi_j\in\cP_T(o)$, then by the
description of renewal indices and induction on $r$, the renewal indices of $w$ are exactly the partial
sums $|\xi_1|,\ |\xi_1|+|\xi_2|,\ \dots,\ |\xi_1|+\dots+|\xi_{r-1}|$. So $w$ determines
$r$ and the lengths $|\xi_j|$. Then $\xi_1$ is the initial segment of $w$ of length $|\xi_1|$,
and $\xi_j=\gamma_u^{-1}(\text{segment})$, where the segment is the part of $w$ between the
$(j-1)$-th and $j$-th of these indices and $u$ is the vertex of $w$ at the $(j-1)$-th, which $w$
determines. The last statement of (b) follows from (a) by induction on $r$.

(c) Injectivity is the uniqueness in (b). By (a) and (b), $w\mapsto(\xi_1,\dots,\xi_r)$ is a
bijection from $\cW_T(o)$ onto the finite nonempty sequences of elements of $\cP_T(o)$, and from
$\cW(o)$ onto those of elements of $\cP(o)$, under which lengths add. Summing $z^{|w|}$ over $r$ and
over the sequences of length $r$ gives the identities.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:nonsawprime}]
\emph{Step 1: a $(+)$t-bridge that is not self-avoiding.} If the given t-bridge $t$ is a $(+)$t-bridge,
let $w:=t$. If $t=(t_0,\dots,t_n)$ is a $(-)$t-bridge, let $w:=(\xdn{t_n},t_n,t_{n-1},\dots,t_0)$. Since
$h(\xdn{t_n})<h(t_n)\le h(t_i)$ for all $i$, the vertex $\xdn{t_n}$ is not on $t$, the edge
$\langle\xdn{t_n},t_n\rangle$ is not an edge of $t$, and $w$ is a trail. Its first vertex is strictly
lowest, and its last vertex $t_0$ satisfies $h(t_0)>h(t_i)$ for $i\ge1$; so $w$ satisfies
\eqref{eq:bridge}. It contains $t^\rev$, so it is not self-avoiding.

\emph{Step 2: start at $o$.} Lemma~\ref{lem:connectors} with $x=o$ and $y=w_0$ gives $\gamma\in H$ and
a path $\nu$ from $o$ to $\gamma(w_0)$ such that every vertex of $\nu$ other than $o$ is higher than
$o$, and every vertex other than $\gamma(w_0)$ is lower than $\gamma(w_0)$. Every vertex of $\gamma(w)$
has height at least $h(\gamma(w_0))$, by Lemma~\ref{lem:invariance} and \eqref{eq:bridge} for $w$,
while every edge of $\nu$ has an endpoint other than $\gamma(w_0)$, of height less than
$h(\gamma(w_0))$. So $\nu$ and $\gamma(w)$ are edge-disjoint, and $t':=\nu\cdot\gamma(w)$ is a trail.
Its vertices after $o$ have height greater than $h(o)$, and its last vertex, which is highest on
$\gamma(w)$, is higher than every vertex of $\nu$ other than $\gamma(w_0)$. So $t'$ is a $(+)$t-bridge
from $o$, and it is not self-avoiding.

\emph{Step 3: end in $Ho$.} Let $u$ be the last vertex of $t'$ and $t'':=t'\cdot\eta_u$. Every
vertex of $\eta_u$ other than $u$ has height greater than $h(u)$, which is at least every height on
$t'$; so no edge of $\eta_u$ is an edge of $t'$. Thus $t''$ is a trail satisfying \eqref{eq:bridge},
its last vertex lies in $Ho$, and it is not self-avoiding: $t''\in\cW_T(o)\setminus\cW(o)$.

\emph{Step 4: a prime factor.} By Lemma~\ref{lem:renewal}(b), some prime factor of $t''$ lies in
$\cP_T(o)\setminus\cP(o)$.
\end{proof}

In Step~4 one can also see directly that a repeated vertex $t''_i=t''_j$ with $i<j$ lies in a single
prime factor: a renewal index $k$ with $i\le k<j$ would give $h(t''_i)\le h(t''_k)<h(t''_j)$.

\section{Two lemmas on graphs}\label{sec:graphs}

In Sections~\ref{sec:graphs} to~\ref{sec:proofs}, with the conventions of Section~\ref{sec:prelim},
$G\in\cG_d$ and $h:V\to\Z$ satisfies condition (c); no group acting on $h$ is involved.

\subsection{Finite sets have large boundary}

The following is the edge form of the atom argument, which goes back to Watkins~\cite{Watkins} and
Mader~\cite{Mader}; Mader showed that a finite connected vertex-transitive graph has
edge-connectivity equal to its degree. We include the proof for finite sets in an infinite graph.

\begin{lemma}\label{lem:atoms}
Let $G\in\cG_d$. Every finite nonempty set $K\subset V$ satisfies $|\bd K|\ge d$.
\end{lemma}

\begin{proof}
Let $m$ be the minimum of $|\bd K|$ over finite nonempty $K\subset V$; then $m\ge1$, because $G$
is connected and infinite. Among the finite nonempty sets with $|\bd K|=m$ let $K_0$ be one of
smallest cardinality. For $g\in\Aut(G)$ the set $K_1:=gK_0$ has the same properties. Suppose that
$K_0\cap K_1\ne\emptyset$ and $K_0\ne K_1$. The boundary is submodular:
$|\bd(K_0\cap K_1)|+|\bd(K_0\cup K_1)|\le|\bd K_0|+|\bd K_1|=2m$. Since $K_0\cup K_1$ is finite and
nonempty, $|\bd(K_0\cup K_1)|\ge m$, so $|\bd(K_0\cap K_1)|\le m$ with
$0<|K_0\cap K_1|<|K_0|$, contradicting the choice of $K_0$.

Hence every $gK_0$ equals $K_0$ or is disjoint from it. For $x,y\in K_0$ choose $g\in\Aut(G)$ with
$gx=y$; then $gK_0$ meets $K_0$, so $gK_0=K_0$. Thus the stabiliser of the set $K_0$ acts
transitively on $K_0$, and every vertex of $K_0$ has the same number $k$ of neighbours in $K_0$ and
$d-k$ outside it. Therefore $m=|K_0|(d-k)$. Since $m\ge1$ we have $k\le d-1$, and $|K_0|\ge k+1$
because $G$ has no parallel edges. So $m\ge(k+1)(d-k)=d+k(d-1-k)\ge d$.
\end{proof}

\subsection{A dichotomy}

\begin{lemma}\label{lem:dichotomy}
In any graph without loops or parallel edges, at least one of the following holds.
\begin{enumerate}
\item[\textup{(A)}] There are vertices $u\ne v$ and three pairwise edge-disjoint paths from $v$ to
$u$.
\item[\textup{(B)}] Every edge lies in at most one cycle.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that an edge $e$ lies in two distinct cycles $C_1$ and $C_2$. Neither edge set contains the
other, since a cycle with an edge removed is a path and contains no cycle. So $C_2$ has an edge
$f=yy'$ not in $C_1$. Follow $C_2$ from $y'$, in the direction away from $f$, to the first vertex
$b$ on $C_1$, and from $y$ in the other direction to the first vertex $a$ on $C_1$; both exist
because the endpoints of $e$ lie on $C_1$. Let $Q$ be the part of $C_2$ from $a$ to $b$ through
$f$. Its inner vertices are not on $C_1$, and none of its edges is in $C_1$: an edge with an
endpoint off $C_1$ is not in $C_1$, and if $Q$ is the single edge $f$ then $f\notin C_1$ by choice.
If $a=b$, the two traversals and $f$ would together cover $C_2$, so that $Q$ would be all of $C_2$
and would contain $e$; but no edge of $Q$ is in $C_1$. So $a\ne b$, and $Q$ together with the two
arcs of $C_1$ between $a$ and $b$ are three pairwise edge-disjoint paths from $a$ to $b$.
\end{proof}

Graphs satisfying (B) are sometimes called cactus graphs. An \emph{ear} of a cycle $Z$ is a path
joining two distinct vertices of $Z$ with no inner vertex on $Z$ and no edge in $Z$.

\begin{lemma}\label{lem:ears}
If \textup{(B)} holds, then no cycle has an ear, and every edge that lies in no cycle is an
isthmus.
\end{lemma}

\begin{proof}
If $Q$ is an ear of $Z$ with ends $a\ne b$, then $Q$ together with either arc of $Z$ between $a$
and $b$ is a cycle; the two cycles obtained are distinct and share the edges of $Q$, contrary to
(B). If an edge $xy$ is not an isthmus, a path from $x$ to $y$ that avoids $xy$ forms a cycle with
it.
\end{proof}

\section{Three edge-disjoint paths}\label{sec:flow}

\begin{proposition}\label{prop:flow}
Let $d\ge4$, let $G\in\cG_d$, and let $h:V\to\Z$ satisfy condition \textup{(c)}. If \textup{(A)}
holds, then $G$ has a looped line.
\end{proposition}

\begin{proof}
Let $P_1,P_2,P_3$ be pairwise edge-disjoint paths from $v$ to $u\ne v$, and let $\Gamma$ be their
union, a finite graph.

\emph{Step 1: a network.} Fix an integer $N\ge1$ with $|h(y)|<N$ for every vertex $y$ of $\Gamma$,
and put
\[
S:=\{y:-N<h(y)<N\},\qquad T_+:=\{y:h(y)\ge N\},\qquad T_-:=\{y:h(y)\le-N\}.
\]
Let $\lambda:=\max\{\dist(v,y):y\in V(\Gamma)\}$, fix an integer $R\ge\lambda+4N+2$, and let
$W:=B(v,R)\cap S$, a finite set containing $V(\Gamma)$. Consider the directed network with node
set $W\cup\{\up,\dn,s\}$ and the following arcs:
\begin{itemize}
\item for each edge $xy$ of $G$ with $x,y\in W$, the arcs $x\to y$ and $y\to x$, each of capacity
$1$;
\item for each edge $xy$ of $G$ with $x\in W$ and $y\in T_+$, an arc $x\to\up$ of capacity $1$,
and for each edge $xy$ with $x\in W$ and $y\in T_-$, an arc $x\to\dn$ of capacity $1$; arcs coming
from different edges are distinct;
\item arcs $\up\to s$ and $\dn\to s$ of capacity $1$, and an arc $u\to s$ of capacity $2$.
\end{itemize}
Edges of $G$ that leave $B(v,R)$ inside $S$ give no arc; items (3)--(5) below show that the
truncation at radius $R$ does no harm. The source is $v$ and the sink is $s$; the total capacity
into $s$ is $4$.

\emph{Step 2: every cut has capacity at least $4$.} Let $X$ be a set of nodes with $v\in X$ and
$s\notin X$, and let $\capa(X)$ be the total capacity of the arcs from $X$ to its complement. We
use two directed paths in the network. An increasing ray from $v$ reaches $T_+$ after at most $2N$
steps; its vertices before that lie in $S$ and within distance $2N\le R$ of $v$, hence in $W$.
This gives a directed path $\pi_+$ from $v$ to $\up$, each arc of which goes from a vertex to a
strictly higher one or into $\up$. Similarly there is a directed path $\pi_-$ from $v$ to $\dn$,
each arc of which goes strictly down or into $\dn$. The paths $\pi_+$ and $\pi_-$ have no arc in
common.

\emph{Case $u\in X$.} The arc $u\to s$ contributes $2$. If $\up$ and $\dn$ are both in $X$, their
arcs to $s$ contribute $2$ more. If exactly one of them is in $X$, say $\up$, then $\up\to s$
contributes $1$ and some arc of $\pi_-$ leaves $X$. If neither is in $X$, an arc of $\pi_+$ and an
arc of $\pi_-$ leave $X$, and these are distinct. In all cases $\capa(X)\ge4$.

\emph{Case $u\notin X$.} Each $P_i$ is a directed path in the network from $v\in X$ to
$u\notin X$, so it has an arc $\alpha_i$ leaving $X$, and $\alpha_1,\alpha_2,\alpha_3$ are distinct
because the $P_i$ are edge-disjoint. Hence $\capa(X)\ge3$. Suppose that $\capa(X)=3$. Then the arcs
leaving $X$ are exactly $\alpha_1,\alpha_2,\alpha_3$. In particular $\up,\dn\notin X$, since
otherwise an arc into $s$ would be a fourth one, and no arc $x\to\up$ or $x\to\dn$ has $x\in X$.
Let $F$ be the set of the three edges of $\Gamma$ underlying $\alpha_1,\alpha_2,\alpha_3$, and let
$K$ be the vertex set of the component of $v$ in the graph obtained from the induced subgraph
$G[W]$ by deleting the edges of $F$.
\begin{enumerate}
\item[(1)] $K\subset X$. Along a path from $v$ in $G[W]$ that avoids $F$, each step from a vertex
of $X$ is an arc whose edge is not in $F$, so it does not leave $X$.
\item[(2)] No vertex of $K$ has a neighbour in $T_+\cup T_-$. Such an edge would give an arc from a
vertex of $X$ to $\up$ or $\dn$.
\item[(3)] Every $x\in K$ satisfies $\dist(v,x)\le\lambda+2N$ or $\dist(v,x)\ge R-2N$. Take an
increasing ray $(x=x_0,x_1,\dots)$. Since $h(x)>-N$ and $h<N$ on $K$, there is a first index
$j\le2N$ with $x_j\notin K$. By (2), $x_j\in S$. If $x_j\in B(v,R)$, then $x_j\in W$, and the edge
$x_{j-1}x_j$ of $G[W]$ joins $K$ to a vertex outside $K$; so it is in $F$, $x_{j-1}$ is a vertex of
$\Gamma$, and $\dist(v,x)\le\dist(v,x_{j-1})+j-1\le\lambda+2N$. Otherwise $\dist(v,x_j)>R$ and
$\dist(v,x)\ge R-2N$.
\item[(4)] $K\subset B(v,\lambda+2N)$. The set $K$ is connected and contains $v$, and
$\dist(v,\cdot)$ changes by at most $1$ along an edge. By (3) it does not take the values
$\lambda+2N+1,\dots,R-2N-1$ on $K$, and there is at least one such value because
$R\ge\lambda+4N+2$.
\item[(5)] $\bd K\subset F$, where $\bd K$ is the boundary of $K$ in $G$. Let $xy\in E$ with
$x\in K$ and $y\notin K$. By (4), $\dist(v,y)\le\lambda+2N+1\le R$, and by (2), $y\in S$. So
$y\in W$ and $xy$ is an edge of $G[W]$ leaving the component $K$; hence $xy\in F$.
\end{enumerate}
Thus $K$ is a finite nonempty set of vertices with $|\bd K|\le3<d$, which contradicts
Lemma~\ref{lem:atoms}. So $\capa(X)\ge4$ in this case as well.

\emph{Step 3: the flow and the line.} By the max-flow min-cut theorem \cite{FordFulkerson} and the
integrality of maximal flows in networks with integer capacities, there is an integral flow of
value $4$ from $v$ to $s$. If the flow uses both arcs $x\to y$ and $y\to x$ of some edge, set both
to $0$; conservation and the value are unchanged. Removing flow around directed cycles and
decomposing, we obtain four directed paths from $v$ to $s$ that use each arc at most once, except
that two of them end with the arc $u\to s$; the other two end with $x_+\to\up\to s$ and with
$x_-\to\dn\to s$. They use each edge of $G[W]$ at most once in total. Deleting the nodes
$\up,\dn,s$ gives, in $G$, two paths $P_1',P_2'$ from $v$ to $u$ in $G[W]$; a path $Q_+$ from $v$
to $x_+$ in $G[W]$ followed by an edge $x_+y_+$ with $y_+\in T_+$; and a path $Q_-$ from $v$ to
$x_-$ in $G[W]$ followed by an edge $x_-y_-$ with $y_-\in T_-$. These four use pairwise disjoint
sets of edges: the edges $x_+y_+$ and $x_-y_-$ have an endpoint outside $S$, so they are not edges
of $G[W]$, and they are distinct because $T_+\cap T_-=\emptyset$. Extend $Q_+$ by an increasing
ray from $y_+$: all its vertices are in $T_+$, so its edges meet none of those already used.
Extend $Q_-$ by a decreasing ray from $y_-$, whose vertices are in $T_-$. Call the extended paths
$J_+$, an up-ray from $v$, and $J_-$, a down-ray from $v$.

Let $t$ be the walk that follows $J_-$ towards $v$, then $P_1'$ from $v$ to $u$, then $P_2'$ from
$u$ back to $v$, then $J_+$. Its edges are distinct, so it is a doubly infinite trail; $h$ tends
to $-\infty$ at one end and to $+\infty$ at the other; and it visits $v$ twice, since $u\ne v$. So
$t$ is a looped line.
\end{proof}

In this proof condition (c) provides the monotone paths $\pi_\pm$, the rays of Step~3 and the ray
of item (3); items (3) and (4) use an increasing ray from each vertex of $K$ to show that $K$
stays near $\Gamma$. The hypotheses $d\ge4$ and vertex-transitivity enter only through
Lemma~\ref{lem:atoms}, applied after item (5).

\section{Every edge in at most one cycle}\label{sec:cactus}

\begin{proposition}\label{prop:cactus}
Let $d\ge4$, let $G\in\cG_d$ be not a tree, and let $h:V\to\Z$ satisfy condition \textup{(c)}. If
\textup{(B)} holds, then $G$ has a looped line.
\end{proposition}

The claims in the following proof are made under the hypotheses of the proposition.

\begin{proof}
Since $G$ is vertex-transitive and has a cycle, every vertex lies on a cycle. By (B), distinct
cycles through a vertex $x$ use disjoint pairs of edges at $x$. So the number $\kappa$ of cycles
through $x$ satisfies $1\le\kappa\le d/2$, and it is the same for all vertices by transitivity.
By Lemma~\ref{lem:ears} the remaining $d-2\kappa$ edges at each vertex are isthmuses. For vertices
$x,y$ of a path $\ell$ we write $\ell[x,y]$ for the part of $\ell$ between them.

\begin{claim}\label{cl:one}
Let $\ell$ be a self-avoiding line, $x$ a vertex of $\ell$, and $Z$ a cycle through $x$. If $Z$ and
$\ell$ have no edge in common, there is a looped line. If they have an edge in common, then $\ell$
uses an edge of $Z$ at $x$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:one}]
In the first case, follow $\ell$ to $x$, go around $Z$, and continue along $\ell$. In the second
case let $e$ be a common edge and let $y$ be the endpoint of $e$ nearer to $x$ along $\ell$; if
$y=x$ there is nothing to prove. Suppose that the first edge of $\ell[x,y]$ is not in $Z$, and let
$x'$ be the first vertex of $\ell[x,y]$ after $x$ that lies on $Z$; it exists because $y$ is on
$Z$, and $x'\ne x$. The path $\ell[x,x']$ has no inner vertex on $Z$ and no edge in $Z$: if it is a
single edge, that edge is the first edge of $\ell[x,y]$; otherwise each of its edges has an
endpoint off $Z$. So it is an ear of $Z$, contrary to Lemma~\ref{lem:ears}.
\end{proof}

\emph{The case $\kappa\ge2$.} Let $\ell$ be a strictly increasing doubly infinite path, and suppose
that there is no looped line. By Claim~\ref{cl:one}, at every vertex $x$ of $\ell$ each of the
$\kappa$ cycles through $x$ contributes an edge at $x$ to $\ell$. These edges are distinct and
$\ell$ has two edges at $x$, so $\kappa=2$ and the two edges of $\ell$ at $x$ lie in different
cycles. Fix an edge $ab$ of $\ell$. By the above at $x=a$, it lies on a cycle $Z$, and the edges of
$\ell$ adjacent to $ab$ are not in $Z$. The line $\ell$ visits no vertex of $Z$ other than $a$ and
$b$: otherwise the part of $\ell$ beyond $a$, or beyond $b$, leaves $Z$ by an edge not in $Z$ and
returns to $Z$ at a vertex different from the one where it left, and its part up to the first
return is an ear of $Z$. Let $Z_{ab}$ be the arc of $Z$ from $a$ to $b$ other than the edge $ab$;
it has at least two edges. Replacing $ab$ by $Z_{ab}$ in $\ell$ gives a doubly infinite path
$\ell'$ with the same two ends, a self-avoiding line. Let $x$ be an inner vertex of $Z_{ab}$. It
lies on exactly two cycles, $Z$ and another cycle $Z'$, which have no common edge. Both edges of
$\ell'$ at $x$ are in $Z$, so $\ell'$ uses no edge of $Z'$ at $x$. By the second part of
Claim~\ref{cl:one}, $Z'$ and $\ell'$ have no edge in common, and by the first part there is a
looped line, a contradiction.

\emph{The case $\kappa=1$.} Every vertex $x$ lies on exactly one cycle $Z_x$ and on $d-2\ge2$
isthmuses. For an isthmus $\beta=xy$, the \emph{side} $Y(\beta,y)$ is the component containing $y$
of the graph obtained by deleting $\beta$. We say that a side $Y(\beta,y)$ is \emph{up-going} if it
contains an up-ray from $y$, and \emph{down-going} if it contains a down-ray from $y$; it may be
both.

\begin{claim}\label{cl:two}
For every isthmus $\beta=xy$, the side $Y(\beta,y)$ is up-going or down-going.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:two}]
A strictly increasing doubly infinite path through $y$ uses $\beta$ at most once, so one of its two
halves from $y$ avoids $\beta$ and stays in $Y(\beta,y)$.
\end{proof}

\begin{claim}\label{cl:three}
If a vertex $x$ has two distinct isthmuses $\beta_1=xy_1$ and $\beta_2=xy_2$ such that
$Y(\beta_1,y_1)$ is down-going and $Y(\beta_2,y_2)$ is up-going, then there is a looped line.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:three}]
Take a down-ray from $y_1$ in $Y(\beta_1,y_1)$ traversed towards $y_1$, then $\beta_1$, then the
circuit of $Z_x$ from $x$ to $x$, then $\beta_2$, then an up-ray from $y_2$ in $Y(\beta_2,y_2)$.
Neither side contains $x$, because $\beta_i$ is an isthmus. The two sides are disjoint: a common
vertex would give a walk from $y_1$ to $y_2$ avoiding $x$, hence with $\beta_2$ a walk from $y_1$
to $x$ avoiding $\beta_1$, contradicting that $\beta_1$ is an isthmus. Neither side meets $Z_x$,
because an isthmus lies on no cycle, so that $Z_x$ lies in the component of $x$ when $\beta_i$ is
deleted. So the edges of the walk are distinct, and it visits $x$ twice.
\end{proof}

Suppose now that no vertex is as in Claim~\ref{cl:three}. Fix a vertex $x$. If some side at $x$
is both up-going and down-going, any other side at $x$ is up-going or down-going by
Claim~\ref{cl:two}, and Claim~\ref{cl:three} applies to the two; and if one side is only up-going
and another only down-going, Claim~\ref{cl:three} applies again. Hence:
\begin{equation}\label{eq:star}
\tag{$\star$}
\parbox{0.84\textwidth}{at every vertex $x$, either all the sides $Y(\beta,y)$ of the isthmuses
$\beta=xy$ at $x$ are up-going and not down-going, or all of them are down-going and not
up-going.}
\end{equation}
Fix $x$ and suppose that all its sides are up-going and not down-going; the other case is the same
with $h$ replaced by $-h$. Let $\beta_1=xy_1$ be an isthmus at $x$. The vertex $y_1$ has another
isthmus $\beta'=y_1y'\ne\beta_1$. The side $Y(\beta',y')$ is connected and contains neither $y_1$
nor $x$: if it contained $x$, then $y_1$, which is joined to $x$ by $\beta_1\ne\beta'$, would lie
in it. So it contains no endpoint of $\beta_1$, and it is joined to $y_1$ by $\beta'$ after
deletion of $\beta_1$; thus $Y(\beta',y')\subset Y(\beta_1,y_1)$. If $Y(\beta',y')$ were
down-going, a down-ray from $y'$ in it, preceded by the edge $y_1y'$, would be a down-ray from
$y_1$ in $Y(\beta_1,y_1)$, which is not down-going. So $Y(\beta',y')$ is up-going and not
down-going by Claim~\ref{cl:two}, and by \eqref{eq:star} applied at $y_1$, all the sides at $y_1$
are up-going and not down-going. One of them is $Y(\beta_1,x)$, the component of $x$ when $\beta_1$
is deleted: it contains no down-ray from $x$. Now take a decreasing ray $(x=x_0,x_1,\dots)$. If it
avoids $\beta_1$, it is a down-ray from $x$ in $Y(\beta_1,x)$, which is impossible. If it uses
$\beta_1$, then, being a path that starts at $x$, it uses $\beta_1$ as its first edge, so that
$(x_1,x_2,\dots)$ is a down-ray from $y_1$ in $Y(\beta_1,y_1)$, which is impossible as well. Hence
some vertex is as in Claim~\ref{cl:three}, and there is a looped line.
\end{proof}

\section{Proof of Theorem~\ref*{thm:line}, and two examples}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:line}]
By Lemma~\ref{lem:dichotomy}, (A) or (B) holds, and Proposition~\ref{prop:flow} or
Proposition~\ref{prop:cactus} applies.
\end{proof}

In the proof of Theorem~\ref{thm:line}, vertex-transitivity is used in Lemma~\ref{lem:atoms} and at
the start of the proof of Proposition~\ref{prop:cactus}, where every vertex lies on the same positive
number of cycles. The absence of parallel edges is used there in Lemma~\ref{lem:atoms} and in the
proof of Proposition~\ref{prop:cactus}, where the arc $Z_{ab}$ has an inner vertex.

\begin{example}[Parallel edges]\label{ex:doubled}
Let $G$ be the graph on $\Z$ in which $i$ and $i+1$ are joined by two edges, and let $h(i)=i$. It
is vertex-transitive of degree $4$ and has cycles of length $2$. A line crosses each pair of
parallel edges an odd number of times, hence exactly once, so it visits every vertex exactly once:
every line is self-avoiding.
\end{example}

\begin{example}[Vertex-transitivity is needed]\label{ex:nontransitive}
Take a triangle with vertices $a,b,c$ and attach to each of them two infinite trees in which
every vertex has three children, by an edge from the vertex to the root of the tree. The
resulting graph has no loops or parallel edges, and all its vertices have degree $4$. Put
$h(a)=0$, $h(b)=1$, $h(c)=2$, let $h$ decrease by $1$ at each step away from $a$ on the two trees
at $a$, and let it increase by $1$ at each step away from $b$ and from $c$ on the trees attached
there. Condition (c) holds at every vertex. The triangle is the only cycle, so a closed sub-walk of
a trail is a circuit of the triangle from one of its vertices back to the same vertex, and a line
containing it arrives at that vertex from one of its two trees and leaves into the other. Both
ends of the line then stay in trees attached at the same vertex, where $h$ tends to $-\infty$ at
both ends if the vertex is $a$, and to $+\infty$ at both ends if it is $b$ or $c$, which is
impossible. So every line is self-avoiding. The proof of Proposition~\ref{prop:cactus} needs every
vertex to lie on a cycle, so that Claim~\ref{cl:three} and hence \eqref{eq:star} are available at
the neighbour $y_1$ as well as at $x$; in this example the vertices of the trees lie on no cycle.
\end{example}

\section{From a looped line to a t-bridge: proof of Theorem~\ref*{thm:answer}}\label{sec:reduction}

Steps 1 and 2 of the following proof are the device of \cite[proof of Proposition~6.2]{Grimmett}.
Step~3 uses the connectors of Lemma~\ref{lem:connectors}.

\begin{lemma}\label{lem:reduction}
Let $(h,H)$ be a graph height function on $G\in\cG$, and suppose that there is a looped line.
Then there are a cycle $C$, a vertex $v$ of $C$, an element $\gamma\in H$ and a $(+)$t-bridge
from the root $0$ that contains $\gamma(p(C,v))$ as a consecutive segment. In particular
$p(C,v)\in\Sigma^+_{T,b}$.
\end{lemma}

\begin{proof}
Let $t$ be a looped line and fix $i<j$ with $t_i=t_j$.

\emph{Step 1: a finite piece of $t$ satisfying \eqref{eq:bridge}.} Since $h(t_k)\to+\infty$ as
$k\to+\infty$, the minimum of $h(t_k)$ over $k\ge i$ exists. Since $h(t_k)\to-\infty$ as
$k\to-\infty$, there is $k_0<i$ at which $h(t_{k_0})$ is smaller than this minimum. The minimum of
$h(t_k)$ over $k\ge k_0$ is attained at finitely many indices; let $r$ be the largest. Then $r<i$,
and $h(t_k)>h(t_r)$ for all $k>r$. Choose $k_1>j$ with $h(t_{k_1})>\max\{h(t_k):r\le k\le j\}$, and
let $r'$ be the smallest index in $[r,k_1]$ at which $\max\{h(t_k):r\le k\le k_1\}$ is attained.
Then $r'>j$ and $h(t_k)\le h(t_{r'})$ for $r\le k\le r'$. The trail
$w:=(t_r,\dots,t_{r'})=(w_0,\dots,w_n)$ therefore satisfies \eqref{eq:bridge}, and it is not
self-avoiding because it contains $t_i$ and $t_j$.

\emph{Step 2: a circuit.} Let $j'$ be the smallest index for which $w_{j'}=w_{i'}$ for some
$i'<j'$. The vertices $w_{i'},\dots,w_{j'-1}$ are distinct, so $(w_{i'},\dots,w_{j'})$ is a closed
walk around a cycle $C$; its length is at least $3$, because $G$ has no loops or parallel edges,
so that a closed walk of length $2$ repeats an edge. With $v:=w_{i'}$, this segment of $w$ is the
circuit $p(C,v)$. It is a t-pattern: if $\langle p_k,p_{k+1}\rangle$ were a $(+)$cut-edge of
$p=p(C,v)$, whose first and last vertices are both $v$, we would have $h(v)\le h(p_k)<h(v)$, and a
$(-)$cut-edge gives the reverse inequalities.

At this point $w$ is a trail satisfying \eqref{eq:bridge} that contains $p(C,v)$. We now move the
start of the t-bridge to the root.

\emph{Step 3: a connector from the root.} Lemma~\ref{lem:connectors} with $x$ the root $0$ and
$y=w_0$ gives
$\gamma\in H$ and a path $\nu$ from $0$ to $\gamma(w_0)$ such that every vertex of $\nu$ other than
its first has height greater than $h(0)$, and every vertex other than its last has height less than
$h(\gamma(w_0))$.

By difference-invariance and Step~1, $\gamma(w)$ is a trail from $\gamma(w_0)$ all of whose
vertices have height at least $h(\gamma(w_0))$, and whose last vertex has maximal height. Every
edge of $\nu$ has an endpoint of height less than $h(\gamma(w_0))$, and no edge of $\gamma(w)$ has
one, so $\nu$ followed by $\gamma(w)$ is a trail. It starts at $0$, all its later vertices are
strictly higher than $0$, and its last vertex has maximal height: it is a $(+)$t-bridge from the
root, and it contains $\gamma(p(C,v))$ as a consecutive segment.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:answer}]
A graph height function satisfies condition (c), so Theorem~\ref{thm:line} gives a looped line,
and Lemma~\ref{lem:reduction} gives a cycle $C$, a vertex $v$ of $C$, an element $\gamma\in H$ and
a $(+)$t-bridge from the root that contains $\gamma(p(C,v))$ as a consecutive segment.
\end{proof}

The group $H$ and the invariance of $h$ are used only in Step~3.

\appendix

\section{The Hammersley--Welsh decomposition}\label{app:HW}

We prove Lemma~\ref{lem:HW}, following \cite[proof of Proposition~2.5]{BDGS} with $h$ in place of
the first coordinate. Let $\omega=(v_0,\dots,v_n)$, $n\ge1$, be a half-space walk from $v_0=y$. Put
$i_0:=0$ and $\epsilon_j:=(-1)^{j-1}$, and, while $i_{j-1}<n$,
\[
a_j:=\max_{i_{j-1}\le i\le n}\epsilon_j\bigl(h(v_i)-h(v_{i_{j-1}})\bigr),\qquad
i_j:=\max\bigl\{i\in[i_{j-1},n]:\epsilon_j\bigl(h(v_i)-h(v_{i_{j-1}})\bigr)=a_j\bigr\}.
\]
We show that the procedure stops at some $k\ge1$ with $i_k=n$, that $a_1>a_2>\dots>a_k\ge1$, and
that $\pi_j:=(v_{i_{j-1}},\dots,v_{i_j})$ is a $(+)$bridge of span $a_j$ for odd $j$ and a
$(-)$bridge of span $a_j$ for even $j$.

Put $\epsilon_0:=-1$, and consider the statement
\[
(I_j)\qquad \epsilon_j\bigl(h(v_i)-h(v_{i_j})\bigr)<0\qquad\text{for all }i>i_j .
\]
$(I_0)$ is the half-space property. Assume $(I_{j-1})$ and $i_{j-1}<n$. Since
$\epsilon_j=-\epsilon_{j-1}$, we have $\epsilon_j(h(v_i)-h(v_{i_{j-1}}))>0$ for every $i>i_{j-1}$; so
$a_j>0$ and $i_j>i_{j-1}$. Since $i_j$ is the last maximiser, $(I_j)$ holds. For
$i_{j-1}<i\le i_j$ we have
$0<\epsilon_j(h(v_i)-h(v_{i_{j-1}}))\le a_j=\epsilon_j(h(v_{i_j})-h(v_{i_{j-1}}))$, which is
\eqref{eq:bridge} for $\pi_j$ if $\epsilon_j=+1$ and \eqref{eq:bridgeminus} if $\epsilon_j=-1$; and
$\pi_j$ is self-avoiding as a sub-walk of $\omega$, with span $a_j$.

For $j\ge2$ and $i\ge i_{j-1}$,
\[
\epsilon_j\bigl(h(v_i)-h(v_{i_{j-1}})\bigr)=\epsilon_j\bigl(h(v_i)-h(v_{i_{j-2}})\bigr)
+\epsilon_j\bigl(h(v_{i_{j-2}})-h(v_{i_{j-1}})\bigr).
\]
The second term equals $a_{j-1}$, as $\epsilon_j=-\epsilon_{j-1}$. The first is negative for
$i>i_{j-1}$ by $(I_{j-2})$, since $\epsilon_{j-2}=\epsilon_j$; and the whole expression vanishes at
$i=i_{j-1}$. Hence $a_j<a_{j-1}$. The indices $i_j$ strictly increase, so the procedure stops. The
pieces are determined by $\omega$, and $\omega=\pi_1\cdot\pi_2\cdots\pi_k$. \qed

\section{Connectors}\label{app:connectors}

Connectors of the following kind are constructed in \cite[Proposition~3.2]{GLlocality} and used in
\cite[Proposition~5.3]{Grimmett}; the direct construction below suffices here.

\begin{lemma}[Connectors]\label{lem:connectors}
Let $(h,H)$ be a graph height function on $G\in\cG$. There is $L<\infty$ such that for all
$x,y\in V$ there are $\gamma\in H$ and a path $\nu$ from $x$ to $\gamma(y)$, of length between $1$
and $L$, with $h(u)>h(x)$ for every vertex $u\ne x$ of $\nu$ and $h(u)<h(\gamma(y))$ for every vertex
$u\ne\gamma(y)$ of $\nu$.
\end{lemma}

\begin{proof}
For each ordered pair $(i,j)$ of orbit indices fix a path $\rho_{ij}$ in $G$ from $o_i$ to some vertex
of $Ho_j$, of length $0$ if $i=j$, and let $c_0$ be the maximum, over all pairs and all vertices $u$ of
$\rho_{ij}$, of $|h(u)-h(o_i)|$.

Let $(y=q_0,q_1,\dots,q_{2c_0+1})$ be a decreasing path from $y$, so that
$h(y)-h(q_{2c_0+1})\ge2c_0+1$, and let $Ho_j$ be the orbit of $q_{2c_0+1}$. Let $y_*$ be the first
vertex on an increasing ray from $x$ with $h(y_*)>h(x)+c_0$; it is reached within $c_0+1$ steps. Let
$Ho_i$ be its orbit and $\beta\in H$ with $\beta(o_i)=y_*$. By difference-invariance,
$\beta(\rho_{ij})$ is a path from $y_*$ to a vertex $q'\in Ho_j$ all of whose vertices have height in
$[h(y_*)-c_0,h(y_*)+c_0]$. Choose $\gamma\in H$ with $\gamma(q_{2c_0+1})=q'$. Then
$(\gamma(q_{2c_0+1}),\gamma(q_{2c_0}),\dots,\gamma(q_0))$ is a strictly increasing path from $q'$ to
$\gamma(y)$, and
\[
h(\gamma(y))=h(q')+h(y)-h(q_{2c_0+1})\ \ge\ h(y_*)-c_0+2c_0+1\ >\ h(y_*)+c_0 .
\]
Concatenate the increasing path from $x$ to $y_*$, the path $\beta(\rho_{ij})$, and the increasing
path from $q'$ to $\gamma(y)$. Every vertex of this walk other than its first has height greater than
$h(x)$, because the first piece increases strictly and the other two have heights at least
$h(y_*)-c_0>h(x)$. Every vertex other than its last has height less than $h(\gamma(y))$, because the
first two pieces have heights at most $h(y_*)+c_0$ and the third increases strictly. Erasing loops gives a path $\nu$ from $x$ to $\gamma(y)$ with the same two
properties. Its length is at least $1$ because $h(\gamma(y))>h(x)$, and at most
$L:=(c_0+1)+\max_{i,j}|\rho_{ij}|+(2c_0+1)$.
\end{proof}

\begin{small}

\end{small}

\end{document}